\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=454pt,textheight=650pt,top=70pt,headheight=24pt,headsep=12pt,footskip=30pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,bm}
\usepackage{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,xcolor,fancyhdr,enumitem,titlesec,needspace,xurl}
\definecolor{ink}{HTML}{1B2830}
\definecolor{ocean}{HTML}{274B5A}
\definecolor{slate}{HTML}{495F6B}
\usepackage[colorlinks=true,allcolors=ocean,bookmarksdepth=2,pdfauthor={Thomas Coverdale},
pdftitle={Undecidability of finite classical and quantum memory},pdfsubject={Probability, quantum information and theoretical computer science},pdfkeywords={hidden Markov models, quantum instruments, Hankel rank, probabilistic automata, computability}]{hyperref}
\usepackage{bookmark}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 2pt}{3.5pt}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\guide}[3]{\par\vspace{3.5pt}\noindent\hyperref[#1]{\textbf{#2}\hfill{\sffamily\footnotesize p.~\pageref*{#1}}}\par\nobreak\noindent #3\par}

\newcommand{\namedthm}[2]{\par\addvspace{7pt}\Needspace{3.5\baselineskip}\noindent\phantomsection\textbf{Theorem~#1}\if\relax\detokenize{#2}\relax\else\ (#2)\fi.\enspace\ignorespaces}

\newenvironment{claimbody}{\begingroup\itshape}{\par\endgroup\addvspace{5pt}}
\setlist{leftmargin=1.85em,topsep=4pt,itemsep=3pt,parsep=1pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[2]
\newcommand*{\LeanReleaseURL}{https://github.com/thomasrcoverdale-debug/Physics-Lean/releases/download/v3.0.0/Finite-Memory-Lean-v3.zip}
\newcommand{\LeanRelease}[1]{\ifx\LeanReleaseURL\empty\texttt{#1}\else\href{\LeanReleaseURL}{\texttt{#1}}\fi}
\begin{document}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\thispagestyle{opening}
\pdfbookmark[0]{Undecidability of finite classical and quantum memory}{title}
\begingroup
\centering\color{ink}
{\fontsize{18.7}{22.4}\selectfont\bfseries Undecidability of finite classical\\and quantum memory\par}
\vspace{7pt}
{\large Thomas Coverdale\par}
\endgroup
\vspace{17pt}
\begingroup
\leftskip=16pt\rightskip=16pt\parindent=0pt\parskip=3.5pt
\small
\textsc{Abstract.}\quad Given rational matrices defining a stationary process, can one decide whether any finite hidden Markov model generates it? The problem is complete for the recursively enumerable (RE) sets even with a five-dimensional quantum realization supplied. In a second family, existence of any finite quantum realization is RE-complete. Both families have full support and Hankel rank at most nine. Observations on opposite sides of a single omitted site are independent.

One integer indexes both families. Given any two computable bounds, the respective memory dimensions exceed them simultaneously on arbitrarily large common affirmative inputs. On negative inputs we give tests with exponentially small errors, uniform over mixtures of sources within each fixed memory budget.

We also obtain undecidability results for binary probabilistic automata, residual presentations of eight-state sources and convex hulls of self-affine sets in dimension seven.\par
\endgroup
\vspace{10pt}
\begingroup
\parindent=0pt\parskip=3pt
\guide{sec:1}{Classical and quantum realization}{Theorem 1 gives both decision problems and the simultaneous lower bound on memory size.}
\guide{sec:2}{Two sources from one computation}{A common system of word maps gives positive realizations whenever the computation halts.}
\guide{sec:3}{Rank obstructions and statistical tests}{An irrational rotation and a sequence of exposed corners rule out finite realizations in the two nonhalting cases.}
\guide{sec:4}{Binary probabilistic automata}{Theorem 2 preserves a common geometric length distribution while reducing the alphabet to two letters.}
\guide{sec:5}{Residual presentations and convex hulls}{Theorem 3 treats existence and recognition separately. A geometric corollary concerns seven-dimensional affine contractions.}
\endgroup
\vspace{11pt}
\noindent\textbf{\color{ocean}Lean formalization}\par\nobreak
\begingroup\small\parindent=0pt\parskip=3pt
Theorems 1--3 and the geometric corollary have formal counterparts in Lean 4. The source build passed the audit of 295 proof modules and 4,809 declarations. Its only axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The separate archive \LeanRelease{Finite-Memory-Lean-v3.zip} contains the sources, theorem types and logs. See \hyperref[sec:lean]{page~\pageref*{sec:lean}} for the declaration guide and build instructions.
\par\noindent{\sffamily\scriptsize\color{slate}SHA-256}\quad{\ttfamily\footnotesize 2bfde4129e591f9363b2aa9be6c6c11007ae7cd0f1c15ca2d9bfa1403e177810}\par
\endgroup
\vfill
\noindent\rule{.4\linewidth}{.4pt}\par\nobreak
\begingroup\footnotesize\noindent\hspace{1.6em}\textsc{AI use declaration.}\enspace
Thomas Coverdale directed the research through prompts. OpenAI's ChatGPT and Codex developed the mathematics, wrote the proofs and manuscript, produced the Lean formalization and reviewed the arguments and references. The author makes no claim of independent verification of the proofs or citations.\par\endgroup
\clearpage

\Needspace{6\baselineskip}\section{The realization problem}\label{sec:1}\markright{The realization problem}

Given rational matrices for a stationary process, can we decide whether some finite hidden Markov model generates it? This is the decision form of the classical realization problem \cite{r1}. Monràs and Winter formulated the corresponding problem for quantum instruments \cite{r2}.

Fanizza, Lumbreras and Winter \cite{r3} established both separations relevant here. They gave a finite quantum model for processes with no finite classical model and constructed finite-rank processes with no finite quantum model. Our question concerns \emph{deciding} membership under simultaneous restrictions on rank, dependence and support. The data already specify a valid law, so the difficulty persists after positivity has been guaranteed. For comparison, Kliesch, Gross and Eisert \cite{kge} study the complexity of positivity itself for matrix product operators.

Throughout, completeness means completeness for the recursively enumerable (RE) sets under computable many-one reductions. For a promise problem, each reduction produces inputs satisfying the promise, and the enumerator must accept exactly the affirmative cases among those inputs.

For an alphabet \(\Sigma\) let \(a\) be a column, \(\ell\) a row and \(T_y\) a matrix for each \(y\in\Sigma\), all rational. We use representations of the form \[
 p(y_1\ldots y_n)=\ell T_{y_n}\cdots T_{y_1}a,\qquad
               \ell a=1,\qquad \sum_y T_y=a\ell.                      \tag{1}\label{eq:1}
\] Nonnegative word values then define a stationary process. Summing over one unobserved letter inserts \(a\ell\) and separates the laws on its two sides. This property is called one-dependence. The Hankel matrix \(H_{u,v}=p(uv)\) has rank bounded by the representation dimension, by splitting each product at \(u\).

A \textbf{classical realization} uses a probability vector as initial state and nonnegative letter matrices whose sum is column stochastic. The terminal row sums the coordinates. A \textbf{quantum realization} uses a density matrix, completely positive letter maps with trace-preserving sum and the trace as terminal functional. The competing models may use arbitrary real probabilities or complex matrices. For a stationary law, the compact convex set of initial states realizing the law is preserved by the unobserved update \(U\). Minimize \(\|Ux-x\|\) on this set. The average of \(x,Ux,\ldots,U^{m-1}x\) has displacement \(\|U^m x-x\|/m\to0\), so the minimum is zero.

\namedthm{1}{Finite memory}\label{thm:1}\begin{claimbody}There are two families of nine-dimensional representations of the form \hyperref[eq:1]{(1)}, each over a fixed finite alphabet. For a fixed integer \(b>1\), all entries are rational polynomials of degree at most two in \(s=b^{-n}\), where the integer \(n\ge1\) is the only input. Both families give full-support stationary one-dependent processes.

\begin{enumerate}

\tightlist
\item
  \textbf{Classical memory.} List I comes with a five-dimensional quantum instrument whose unobserved channel is completely depolarizing. Deciding whether it admits any finite classical realization is RE-complete.
\item
  \textbf{Quantum memory.} For list II, deciding whether any finite-dimensional quantum realization exists is RE-complete.
\end{enumerate}

In each family an affirmative input admits a classical model with a strictly positive rational matrix for each letter. On negative inputs the finite submatrices of \(H\) have unbounded nonnegative rank in I and unbounded complex Hermitian positive semidefinite (PSD) rank in II. For each fixed budget in the excluded class, a single test at each sample length distinguishes the target from all mixtures over models within that budget. Both errors decay exponentially in sample length, uniformly over the mixtures. The affirmative inputs coincide for the two lists. Given any two computable budgets \(f(n),g(n)\), there are arbitrarily large affirmative \(n\) for which list I requires more than \(f(n)\) classical states and list II requires quantum dimension greater than \(g(n)\).\end{claimbody}

\Needspace{6\baselineskip}The proof assigns a positive number \(d_w^2\) to each finite word of proposed computation steps. Halting keeps this number bounded away from zero and gives an invariant polytope. Along a nonhalting computation it becomes small enough to expose an irrational rotation in list I and an infinite sequence of corners in list II. Both obstructions survive arbitrary increases in finite memory.

\Needspace{6\baselineskip}\section{Two sources from one computation}\label{sec:2}\markright{Two sources from one computation}

\Needspace{4.5\baselineskip}\subsection{Encoding a computation by pairs of strings}

Fix a deterministic universal Turing machine with an RE-complete halting set on unary inputs. Represent a configuration by a finite tape word between delimiters, marking the scanned letter with the control state. The machine can write at the current cell or move by one cell in either direction. On crossing a delimiter it scans a new blank. Arrange that the initial configuration \(C_n\) is a fixed prefix followed by \(n\) copies of a letter and a fixed suffix.

A tile \((u_i,v_i)\) consumes the top string \(u_i\) and produces the bottom string \(v_i\). Include a copy tile for each unmarked letter, including a delimiter. Each transition consumes the three-letter window centered on the marked cell and produces the updated window. A move across a delimiter extends the window by one cell to retain the delimiter. A halted head has no transition. Thus \(1\le |u_i|\le 3\) and \(|u_i|\le |v_i|\). Start with the empty string on top and \(C_n\) on the bottom. For a tile word \(w=i_1\ldots i_j\) put \[
           U_w=u_{i_1}\cdots u_{i_j},\qquad
           V_w=C_n v_{i_1}\cdots v_{i_j}.
\] Call \(w\) matching if \(U_w\) is a prefix of \(V_w\). At every stage the bottom leads by at least \(|C_n|\ge3\), even on erroneous paths. A mismatch therefore persists on extension. The matching words form a tree, with an infinite path exactly when the machine runs forever. In fact the top must first read \(C_n\). Each complete configuration requires the unique transition tile covering its marked cell. Copying the left neighbor of that cell instead leaves the head at the front, where no tile can consume it. No transition tile can cross the two delimiters between successive configurations. Thus the bottom appends exactly the next configuration. Conversely each machine step gives such a tiling.

We use the partial-solution tree and three-coordinate fractional encoding of Fijalkow et al.\ \cite[Section~4.1, Lemmas~4.1--4.2]{fij}. Equation~\hyperref[eq:2]{(2)} transposes their row-vector update, with a different radix and digit alphabet. Here the tiles are fixed, the input appears only in the initial bottom string, and the symmetric square will turn the signed difference into a positive coordinate.

Number the alphabet by nonzero digits \(1,\ldots,J\) and take \(b=10000(J+1)\). For a string \(u\) let \(x(u)\) be its base-\(b\) fraction and \(h(u)=b^{-|u|}\). The state \[
 v_w=(d_w,h(U_w),h(V_w))^{\mathsf T},\qquad d_w=x(U_w)-x(V_w)
\] is initialized by \(v_\varnothing=(-x(C_n),1,h(C_n))^{\mathsf T}\) and updated by \[
 M_i=\begin{pmatrix}1&x(u_i)&-x(v_i)\\0&h(u_i)&0\\0&0&h(v_i)\end{pmatrix}.
                                                                         \tag{2}\label{eq:2}
\] Both variable entries of the initial vector are affine functions of \(b^{-n}\) by a geometric sum. Treat missing digits as zeros. The strings have unequal lengths and all genuine digits are positive. Hence there is a first disagreement, say in position \(r\) counting from one, and
\[
 |d_w|\ \ge\ b^{-r}-J\sum_{k>r} b^{-k}
   = b^{-r}\left(1-\frac{J}{b-1}\right)>\tfrac12 b^{-r}.
\]
For each fixed input we obtain \[
\begin{aligned}
 \text{halting}\quad &\Longrightarrow\quad \inf_w d_w^2>0,\\
 \text{nonhalting}\quad &\Longrightarrow\quad
   d_{w_j}^2\le b^{-2j}\ \text{on a path with }|w_j|=j.
\end{aligned}                                                           \tag{3}\label{eq:3}
\] For the first line the prefix tree is finitely branching with no infinite path, hence finite. If its height is \(H\), every word longer than \(H\) disagrees by digit \(3(H+1)\). The first \(H+1\) tiles consume at most that many symbols and already disagree with the available bottom string. The finitely many shorter words all have \(d_w\ne0\). For the second, the common prefix has length at least \(j\).

\Needspace{4.5\baselineskip}\subsection{A common set of letter maps}

Use a real symmetric \(3\) by \(3\) block \(C\), write \(X=C_{11}\), and put \(E=e_1e_1^{\mathsf T}\). Use three further real coordinates, in one of the following forms.

\begin{itemize}
\tightlist
\item
  In list I these form a symmetric \(2\) by \(2\) block \(B\). Put \(\ell=\operatorname{tr} C+\operatorname{tr} B\), \(a=(I_3,I_2)/5\), and let the auxiliary seed be \(B_*= \operatorname{diag}(2,0)\). There is a single probe \(t\), acting on this block by \[
             B\longmapsto \tfrac14 R B R^{\mathsf T},
       \qquad R=\begin{pmatrix}3/5&-4/5\\4/5&3/5\end{pmatrix}.
  \] The auxiliary readout is \(F(B)=B_{11}\).
\item
  In list II the auxiliary block is a column \(z\) of length three. Put \(\ell=\operatorname{tr} C+\sum z_i\), \(a=(I_3/3,0)\), and \(z_*=(1,1,1)^{\mathsf T}\). There are two probes \(t,u\), acting respectively by \[
             \tfrac18\operatorname{diag}(4,2,1),\qquad
             \tfrac18\operatorname{diag}(1,2,4).
  \] The auxiliary readout is \(F(z)=z_1-3z_2+2z_3\).
\end{itemize}

Writing \(Z\) for either auxiliary block, define the letter maps on \(p=(C,Z)\) by \[
 \begin{aligned}
 G_{\rm start}(p)&=\ell(p)(v_\varnothing v_\varnothing^{\mathsf T},Z_*),\\
 G_i(p)&=(M_i C M_i^{\mathsf T}, Z/2),\\
 G_{\rm probe}(p)&=(XE,\ \text{specified probe applied to }Z),\\
 G_{\rm read}(p)&=(X+F(Z))a.
 \end{aligned}                                                         \tag{4}\label{eq:4}
\] Each probe and each tile has its own symbol. For a sufficiently small fixed positive rational \(\delta\) use \(T_y=\delta G_y\) on these symbols and the extra symbol \[
                     T_\circ=a\ell-\delta\sum_y G_y.                   \tag{5}\label{eq:5}
\] The two lists may use different fixed scales \(\delta\). Both are chosen before the input is known.

In list I the \(G_y\) extend to completely positive maps on complex \(5\) by \(5\) matrices by discarding the off-diagonal blocks and acting on the diagonal blocks as above. The probe compresses the first block, and start and read measure and prepare. Starting at \(a\), every reachable matrix has six real coordinates in the first block and three in the second. The supplied instrument is given by its Choi matrices. Their entries too are rational polynomials of degree at most two in \(b^{-n}\), since only the prepared seed and its contribution to the extra letter depend on \(n\). The next subsection ensures that the extra letter is completely positive as well.

List I also has a spatial realization. Put independent maximally entangled pairs of dimension five on the bonds of a line. At each site measure the two incident halves with effects \(5J(T_y)\), taking the right half first in the tensor order. We use the unnormalized Choi convention \(J(T)_{ai,bj}=[T(|i\rangle\langle j|)]_{ab}\). These effects sum to the identity. Contraction of successive bond indices gives the trace of the composed maps on \(I_5/5\). Indeed a block of \(m\) sites has \(m-1\) factors \(1/5\) on internal bonds and two boundary states \(I_5/5\), leaving a single factor \(1/5\) after the \(m\) effects. This realizes the law by a single simultaneous layer of identical local measurements.

\Needspace{4.5\baselineskip}\subsection{Positivity and the invariant polytope}

\noindent\textbf{Lemma 1 (uniform scale).} \emph{Each list admits an effectively chosen rational \(\delta>0\) giving strictly positive word probabilities on every input. In list I this choice also gives a quantum instrument.}

\noindent\emph{Proof.} Normalize by positive scalars to \(X=1\). Write \(u=(C_{12},C_{13},C_{22},C_{23},C_{33})\). The two safe polytopes \(P\) are as follows.
\begin{itemize}
\tightlist
\item In I require every remaining diagonal entry of \(C,B\) to lie in \([-1/5,6/5]\) and every off-diagonal entry in \([-1/5,1/5]\).
\item In II require \(u_j,z_i\ge-1/100\) and \(\sum_j u_j+20\sum_i z_i\le3\).
\end{itemize}
In both cases the normalized anchor is interior, and \(\ell,X+F\) are positive throughout. For II, for instance, the budget gives \(z_2\le(3+5/100+40/100)/20\), enough even with the negative coefficient in \(F\).

Tiles and probes take \(P\) strictly inside itself after normalization. Indeed \(|u_j|\le4\). In \hyperref[eq:2]{(2)} the fractions and scale factors are at most \(10^{-4}\), so the new \(X\) lies between \(0.99\) and \(1.01\) and the five new core entries have magnitude at most \(1/1000\). Halving the auxiliary entries leaves strict slack in both sets of inequalities. Each probe preserves \(X\) and zeros \(u\). In I its new off-diagonal entry is \((12B_{11}-7B_{12}-12B_{22})/100\), of magnitude at most \(18.2/100\), and both diagonal entries lie strictly between the bounds by substitution. In II the probe multipliers lie in \([1/8,1/2]\). The sum of the positive \(z_i\) is at most \((3+5/100+60/100)/20\), so the new weighted sum is less than three.

Outside \(P\) we need only the seed and its descendants by tiles and probes. Before the first probe the core is \(v_w v_w^{\mathsf T}\). From that probe on it equals \(d_w^2 E\), where \(w\) is the tile prefix before the first probe. Further tiles and probes leave this core unchanged. In either case \(X>0\). The auxiliary part in list I stays positive semidefinite, so its readout is nonnegative. The strictly positive core term suffices even for a zero auxiliary readout. In list II the auxiliary coordinates are nonnegative. The readout after \(i\) occurrences of \(t\), \(j\) of \(u\) and \(l\) tiles in any order is \[
              2^{-l}8^{-i-j}(2^i-2^j)(2^i-2^{j+1})\ge0.              \tag{6}\label{eq:6}
\] No integer power of two lies strictly between the two roots \(2^j\) and \(2^{j+1}\). Thus \(\ell\) and \(X+F\) are strictly positive on all these rays.

Normalize now by \(\ell=1\). Every entry on the descendant rays has magnitude at most one, by positivity of the blocks or coordinates. On \(P\) after this change of chart the entries have magnitude at most ten, by the displayed bounds. Let \(D=10\) for I and \(D=400\) for II. Substitution in \hyperref[eq:4]{(4)} bounds each coefficient of every \(G_y\) by \(D\) in absolute value, uniformly in the input. For \(h=|\Sigma|\) choose a rational
\[
                    0<\delta<\frac{1}{90000D(h+1)}.
\]
Then \(\delta\sum_y G_y\) changes each coordinate of the anchor in \hyperref[eq:5]{(5)} by at most \(90Dh\delta\le1/1000\). The new \(X\) is positive and substitution in the homogeneous inequalities defining \(P\) gives strict slack.

In I the Choi matrix of \(a\ell\) is \(I_{25}/5\). The block formulas also bound every entry of \(J(G_y)\) by ten in magnitude. Each entry of the scaled sum is therefore at most \(1/1000\) in magnitude. Diagonal dominance gives a positive semidefinite Choi matrix for the extra letter. In both lists the start, read and extra letters return respectively to the seed, the anchor and the interior of \(P\). All these operations preserve positive mass, proving the assertion by induction. \(\square\)

\noindent\textbf{Lemma 2 (halting cone).} \emph{With the scales just chosen, halting gives a classical realization with strictly positive rational letter matrices in each list.}

\noindent\emph{Proof.} The construction follows the invariant-cone principle of Heller, reviewed by Boyle and Petersen \cite[Theorem~4.38]{boyle}. We give the details that ensure strict positivity and rationality. Suppose now that the machine halts. By \hyperref[eq:3]{(3)} every normalized seed descendant at sufficiently large depth lies strictly inside \(P\), uniformly over the word. Indeed \(X\) before normalization is bounded below, the auxiliary entries decay geometrically, and all core entries other than \(X\) decay geometrically or are already zero. Start with the rays through the vertices of \(P\). Work back up the finite tree of earlier descendants in all nine coordinates. At each node choose a small box with rational corners enclosing the node strictly. Require positive mass throughout the box, and require each letter except start to send the box into the interior of the cone already constructed. This is possible by continuity. Tile and probe images lie inside the child cones, while read and the extra letter return strictly inside the base cone by Lemma~1. Adjoin the corners to the generators at each step. Enlarging the cone preserves all previously obtained interior inclusions. The start letter sends every generator to a positive multiple of the root, now interior as well.

Normalize a finite list of rational generators \(g_j\) by \(\ell(g_j)=1\). Each \(T_y g_j\) is a strictly positive rational combination of all the generators. Since \(T_y g_j\) is interior, subtracting a small rational \(\epsilon\sum_i g_i\), \(\epsilon>0\), leaves a point of the cone. Rational linear feasibility gives nonnegative rational coefficients for the difference. Adding \(\epsilon\) to each makes them strictly positive. These coefficients give strictly positive transition-emission matrices whose combined column sums are one. The same interior argument gives a positive rational initial mixture representing the anchor. This model generates \(p\) by linearity. A stationary initial distribution giving the same law exists by the averaging argument in \hyperref[sec:1]{Section~1}. Its entries are strictly positive by positivity of the total transition matrix. The equations for stationarity and the word values are rational linear equations. A basis of their augmented rows reduces them to a finite system, so a positive rational solution also exists. Pairing each letter with the next hidden state gives a strictly positive Markov chain with deterministic output. \(\square\)

\Needspace{6\baselineskip}\section{Nonhalting forces unbounded rank}\label{sec:3}\markright{Nonhalting forces unbounded rank}

Nonnegative rank and complex Hermitian PSD rank are the least \(q\) allowing the respective factorizations below. Ruling out Hermitian factors also rules out real symmetric factors of that size. For a classical model of size \(q\), any finite rectangle of \(H\) factors as inner products of nonnegative vectors in \(\mathbb R^q\). For a quantum model of dimension \(q\) the factors are positive semidefinite Hermitian matrices of order \(q\) paired by trace. Use the unnormalized state after the row word and the adjoint effect for the column word.

Positive row and column scalings are absorbed in the factors. On a fixed rectangle the nonnegative rank bound passes to limits. Normalize each used coordinate of the row factors to sum to one over the rows, rescaling the corresponding coordinate of the column factors inversely. Unused coordinates can be zeroed. The row entries are bounded by one and the column entries by their respective column sums in the original matrix. Compactness gives the assertion. For the matrix factors we pass to real PSD factorizations and use the closedness argument in Section~3.2. Compare Fawzi et al.\ \cite[Theorem~2.12]{fawzi}.

Take the nonhalting path of \hyperref[eq:3]{(3)}. Write \(A_l\) for the start followed by its first \(l\) tiles, and \(r_l=2^l d_{w_l}^2\to0\). In both lists a first probe retains only the core coordinate \(X=d_{w_l}^2\), which the read letter also uses directly if there are no probes. The small residual term \(r_l\) disappears on each fixed rectangle.

\Needspace{4.5\baselineskip}\subsection{List I and a zero diagonal}

The incommensurate rotation in the quantum examples of \cite[Section~2.3]{r3} has an analogue here. We use it to obtain a support obstruction on limiting Hankel rectangles. Write \(\cos\theta=3/5\), \(\sin\theta=4/5\). With rows \(A_l t^i\) and columns \(t^j\,{\rm read}\), formula \hyperref[eq:4]{(4)} gives \[
 \frac{p(A_l t^{i+j}\,{\rm read})}
 {\delta^{l+i+j+2}2^{-l}4^{-i-j}}
       =4^{i+j}r_l+1+\cos(2(i+j)\theta).                                \tag{7}\label{eq:7}
\] The denominator factors into a row and a column weight. For \emph{fixed} finite row and column indices first take \(l\to\infty\). A uniform nonnegative rank bound passes to the matrix with \(r_l=0\). This order matters because the multiplier \(4^{i+j}\) is unbounded. The rotation by \(2\theta\) has infinite order. Indeed \(a_n=25^n\,2\cos(2n\theta)\) satisfies \(a_0=2,\ a_1=-14,\ a_{n+2}=-14a_{n+1}-625a_n\). Thus \(a_n\equiv1\pmod5\) for \(n\ge1\), excluding a return to zero phase. Its nonnegative powers are dense on the circle.

Take \(n=2^q+1\) and fix the distinct row phases \(\alpha_i=2i\theta\) modulo \(2\pi\) for \(0\le i<n\). Choose column phases tending to \(\pi-\alpha_j\). The bound passes to the matrix \((1-\cos(\alpha_i-\alpha_j))_{i,j=1}^n\). Its diagonal is zero and all other entries are positive. Every row factor must have a distinct support, since column \(j\) avoids the support of row \(j\) and meets all the others. This requires \(n\le2^q\). The contradiction excludes even nonnegative representations without probabilistic normalization.

\Needspace{4.5\baselineskip}\subsection{List II and infinitely many corners}

Fanizza, Lumbreras and Winter \cite[Theorems~7--8]{r3} use non-semialgebraic cones to rule out quantum realizations. Here the obstruction comes from infinitely many exposed line segments in a plane. Split the word below immediately before the \(u\) symbols. By \hyperref[eq:6]{(6)}, \[
 \frac{p(A_l t^i u^j\,{\rm read})}{\delta^{l+i+j+2}2^{-l}8^{-i-j}}
 =8^{i+j}r_l+S_{ij},\qquad S_{ij}=(2^i-2^j)(2^i-2^{j+1}).             \tag{8}\label{eq:8}
\] Suppose a uniform Hermitian PSD rank bound \(q\) holds. Passing to real block matrices gives a real PSD bound \(d=2q\), absorbing the factor of two in the trace pairing into one factor.

\par\addvspace{4pt}\noindent\textbf{Passage to the limit.} Write each row and column factor as a sum of \(d\) outer products, with vectors \(u_{ia}\) and \(v_{jb}\). The entry at \(i,j\) is the sum of the squares in the \(d\)-by-\(d\) block of the matrix \(R_{ia,jb}=\langle u_{ia},v_{jb}\rangle\). Conversely any real \(R\) of rank at most \(d\) with these block sums yields such factors. Take growing squares of \hyperref[eq:8]{(8)} with \(l\to\infty\), padding \(R\) by zeros. Each entry is bounded along the sequence by its block norm. A diagonal subsequence converges entrywise, retaining rank at most \(d\). Indeed a nonzero limiting pivot permits elimination, reducing the bound by one on the Schur complement. The limiting block sums are \(S_{ij}\). We obtain PSD matrices \(P_i=\sum_a u_{ia}u_{ia}^{\mathsf T}\) and linear functionals \(b_j\) nonnegative on PSD matrices with \(b_j(P_i)=S_{ij}\).

\par\addvspace{4pt}\noindent\textbf{A tangent at a corner.} We differentiate the row parameters without any regularity assumption on their factors. In the field of real sequences modulo a free ultrafilter, \(X=[2^i]\) is transcendental over the constants, since a nonzero polynomial has only finitely many roots. There is a derivation \(\partial\) killing the constants with \(\partial X=1\). Start with polynomial differentiation, extend to fractions by the quotient rule and take a maximal extension by Zorn's lemma. An omitted transcendental element could be assigned derivative zero. For an algebraic element \(a\) with minimal polynomial \(f\), set \(\partial a=-(\partial_{\rm coeff}f)(a)/f'(a)\). In characteristic zero the denominator is nonzero. This rule respects \(f(a)=0\), hence all polynomial relations, so maximality gives the entire field.

Choose representatives \(w_{ia}\) of the coordinatewise derivatives of the sequences \(u_{ia}\) and put
\[
 Y_i=\sum_a(w_{ia}u_{ia}^{\mathsf T}+u_{ia}w_{ia}^{\mathsf T}).
\]
For every fixed \(j\), differentiating gives \(b_j(Y_i)=2\cdot 2^i-3\cdot 2^j\) on a set in the ultrafilter. These are linear equations on the finite-dimensional vector \((Y_i,2^i,1)\). Take a basis of their coefficient functionals and intersect just the corresponding finitely many sets. At any index \(i\) in the intersection all equations hold, including \(j=i\). Yet \(b_i(P_i)=0\), so each nonnegative quadratic \(b_i((u_{ia}+tw_{ia})(u_{ia}+tw_{ia})^{\mathsf T})\) vanishes at zero and has zero linear coefficient. Thus \(b_i(Y_i)=0\), contradicting the value \(-2^i\).

\par\addvspace{4pt}\noindent\textbf{Geometry of the obstruction.} The same array also gives a planar statement. No convex semialgebraic set contains all \((2^i,4^i)\) while lying above every chord line \(y=3\cdot2^j x-2\cdot4^j\). Each consecutive segment would lie in the boundary. The product of the nonzero polynomials in a finite sign description vanishes there, since all signs are locally constant off its zeros. Restricting to a segment forces the polynomial to vanish on its entire line. The infinitely many distinct slopes contradict the finite degree of a nonzero polynomial. This observation is independent of the rank proof.

\Needspace{4.5\baselineskip}\subsection{Decision and statistical consequences}

Fix a budget. For each allowed size impose normalization and equality of word probabilities through length \(D-1\), where \(D\) is the sum of the real representation dimensions. In the direct sum, the span of paired vectors reached at lengths at most \(j\) begins in dimension one and becomes invariant as soon as it stops growing. At \(j=D-1\) it therefore contains all reachable vectors. Equality is the vanishing of a linear functional on this span. The decision procedure may check extra words and use the full real and imaginary coordinates of complex matrices.

For classical sources parameterize nonnegative entries by squares. For quantum sources use a Gram factor for the initial density matrix and bounded Kraus matrices for the instrument. In dimension \(s\), each outcome needs at most \(s^2\) Kraus matrices, by factoring its \(s^2\times s^2\) Choi matrix. Normalization bounds their real and imaginary coordinates by one. The intermediate states for the tested words are positive with trace at most one. Clearing denominators and summing squared residuals gives a polynomial \(F\) with integer coefficients, nonnegative on \([-1,1]^r\).

Here is the effective gap argument used in the formalization. Let \(d\) bound the degree and \(n\) bound the sum of absolute coefficients. For \(t=1,2,\ldots\) minimize
\[
 tF(x)+\sum_i x_i^{d+2}/(d+2)
\]
on the cube. The values of \(F\) at the minimizers tend to its minimum. At each minimizer, including on boundary faces, the equations
\(x_i^{d+3}=x_i^{d+1}+t(1-x_i^2)\partial_i F(x)\)
hold, including at fixed endpoints. They reduce total degree. Multiplication by \(F\) on the list of monomials with each exponent at most \(d+2\), followed by reduction, gives an integer polynomial matrix in \(t\) with the observed value as an eigenvalue. The vector of monomials includes \(1\).

The leading coefficient in \(t\) of its characteristic polynomial is a nonzero integer polynomial in the eigenvalue and vanishes at the limiting minimum, by division by the highest power of \(t\). Coefficient bounds from these finite reductions and the determinant give a computable \(G\ge1\) such that a positive minimum is at least \(1/G\). Indeed, remove the lowest power of the variable and bound the remaining nonconstant terms on \([0,1]\) by their coefficient sum times the variable. Since \(F\) is \(nd\)-Lipschitz in the maximum norm, testing \(GF<1\) on the uniform grid of mesh \(1/(Gnd+1)\) decides existence of a zero.

Searching over sizes gives recursive enumerability. Both affirmative sets are exactly the halting set by the constructions above. If the disjunction of the two tests at computable budgets \(f(n),g(n)\) covered all but finitely many halting inputs, it would decide halting up to finitely many exceptions. This proves the simultaneous lower bound in \hyperref[thm:1]{Theorem~1}.

\par\addvspace{4pt}\noindent\textbf{An explicit test.} Kiefer and Sistla \cite{ks} compare two given hidden Markov chains. Fix a negative input and a budget \(q\ge1\). We test against every classical model of at most \(q\) states in I, or every quantum instrument of dimension at most \(q\) in II, with arbitrary initial state. Put
\[
 k=\begin{cases}8+q&\text{in I},\\8+q^2&\text{in II},\end{cases}
 \qquad M=|\Sigma|^k.
\]
For a single competitor \(Q\), let \(x\) range over finite nonnegative combinations of the rows \(Q(u\,\cdot)\). Some rational \(\eta>0\) satisfies
\[
             \max_{|v|=k}|p(v)-x(v)|\ge 2\eta
\]
uniformly in \(Q,x\). Indeed, otherwise take a sequence approaching \(p\) at length \(k\). Right consistency gives convergence on shorter words, including the empty word. Each coordinate lies between zero and the empty-word value, so a subsequence converges pointwise to a series \(y\).

Each difference \(p-x\) has Hankel rank at most \(k+1\), since the rows of \(x\) use the same column factors as \(Q\). This bound passes to \(p-y\) by continuity of minors. A shortest disagreement \(w\) would have length \(L>k\). Index rows by the prefixes of lengths \(i=0,\ldots,L\) and columns by the suffixes of lengths \(L-j\), \(j=0,\ldots,L\). The resulting lower triangular matrix has nonzero diagonal and order \(L+1\), a contradiction. Thus \(y=p\). Yet on every finite rectangle the rows of \(x\) retain a nonnegative factorization of order at most \(q\) in I, or a real PSD factorization of order at most \(2q\) by realification in II. Closedness contradicts the rank obstructions above.

We can compute a valid margin. For \(\ell=0,1,\ldots\), put \(\delta=1/(\ell+1)\) and ask whether any single model in budget matches every target word through length \(k\) to within \(\delta\), inclusive. In the bounded polynomial test, impose the state recurrences through this length and replace each output equality by \((\ell+1)(Q(w)-p(w))=z_w\), with separate \(z_w\in[-1,1]\). The finite grid decision for polynomial feasibility makes this check primitive recursive. The gap just proved guarantees a negative answer eventually.

At the first negative answer take \(\eta=\delta/(8M)\). If some \(x\) differed by less than \(2\eta\) on every length-\(k\) word, summing over extensions would give errors at most \(2M\eta=\delta/4\) on all shorter words. In particular \(x(\varnothing)>0\). Normalizing by this mass yields the same model from a normalized nonnegative combination of its reached states. Normalization changes each coordinate by at most \(|1-x(\varnothing)|\le\delta/4\), contradicting the negative answer.

From \(N\) observations take \(m=\lfloor(N+1)/(k+1)\rfloor\) windows of length \(k\) starting at the first letter and leaving one unused letter between windows. Reject if \(m=0\). Otherwise accept when the empirical window law is at total variation distance less than \(\eta/2\) from the target. For each window condition on the history through the previous window, averaging over the intervening letter. For the target each forecast is the target law by one-dependence. Under \(Q\) the first forecast is \(Q\) and later forecasts are \(\sum_a Q(ua\,\cdot)/Q(u)\) on positive-probability histories \(u\). Their mean belongs to the row cone above.

An error therefore forces some window frequency to differ from its mean forecast by at least \(\eta/M\). For a centered indicator \(X\in[-1,1]\), convexity gives \(e^{tX}\le\cosh t+X\sinh t\), so its conditional exponential moment is at most \(e^{t^2/2}\). Iterating with \(t=\pm\eta/M\) and summing over words gives
\[
 \max\left\{\Pr_p(\text{reject}),\ \sup_Q\Pr_Q(\text{accept})\right\}
 \le 2M\exp\left(-\frac{m\eta^2}{2M^2}\right).
\]
The same bound holds after integration over any mixing law on models with measurable word probabilities. The law may depend on \(N\). One draw determines the model for the entire sample.

\Needspace{6\baselineskip}\section{Probabilistic automata on finite words}\label{sec:4}\markright{Probabilistic automata on finite words}

Denis and Esposito \cite[Section~4]{r4} asked whether a multiplicity automaton has an equivalent probabilistic automaton. Here a multiplicity automaton represents a series on finite words by an initial vector, letter matrices and a terminal row. A stochastic language is a probability law on finite words. Equivalence means equality on every word.

\par\addvspace{4pt}\noindent\textbf{Input convention.} A probabilistic automaton (PA) has a probability vector for its initial distribution. At each state the stopping probability and all outgoing letter-transition probabilities sum to one. Following \cite{r4}, we take supplied PAs to be \emph{trimmed}. Every state is reachable from the initial distribution and can reach a stop along a path of positive probability. Indeed, if the maximum probability of never stopping were positive, every maximizing state would have zero stopping probability and all positive transitions from it would lead to maximizers. This contradicts accessibility of a stop. We call the locally normalized data before imposing trimming a PA table. Trimming a table that generates a probability law merely removes unreachable states. This preserves existence of an equivalent PA but can change the recognition question in \hyperref[sec:5]{Section~5}.

\namedthm{2}{Binary alphabet}\label{thm:2}\begin{claimbody}Even among rational multiplicity automata of a fixed dimension over two letters known to give a strictly positive stochastic language, existence of an equivalent probabilistic automaton is RE-complete. Competitors may use arbitrary real probabilities or may be required to use rational probabilities. In the constructed family the length distribution is the same geometric law for all inputs.\end{claimbody}

First keep the alphabet of list I and use \[
                     q(w)=2^{-|w|-1}p(w).                               \tag{9}\label{eq:9}
\] This is realized by halving every letter map and the final functional. It sums to one since the total \(p\)-weight at each length is one. In halting cases the positive rational realization above generates this language by stopping independently with probability \(1/2\) before each emission. The rational initial mixture is supplied by Lemma~2. Conversely, doubling the letter matrices and terminal vector of a probabilistic automaton for \hyperref[eq:9]{(9)} produces a nonnegative representation of \(p\), impossible in the nonhalting case.

\par\addvspace{4pt}\noindent\textbf{One block code for both reductions.} Choose a surjection \(f\) from length-\(b_0\) bit strings onto the letter alphabet. Write \(d_y=|f^{-1}(y)|\). Encode the \emph{unstopped} process \(p\), independently choosing a uniform code \(c\) for each emitted \(y\). Optionally prepend an independent marker bit \(m\) of law \(\mu\) to each code. With no marker let \(m\) be empty and \(\mu(m)=1\). Each block has length \(L\), either \(b_0\) or \(b_0+1\). Apply just one stopping rule, a fair coin before each bit.

For specified complete blocks with \(y_i=f(c_i)\) the resulting stopped law satisfies
\[
 q_{\mathrm{enc}}(m_1c_1\cdots m_jc_j)
 =2^{-(L-1)j}\,q(y_1\cdots y_j)
       \prod_{i=1}^j\frac{\mu(m_i)}{d_{y_i}}.
 \tag{9a}\label{eq:decode}
\]
Indeed \(Lj\) bits must survive before the final stop, compared with \(j\) letters in \hyperref[eq:9]{(9)}. The same identity holds for continuation laws at block boundaries. It gives injectivity by choosing one positive-probability code and marker per letter. For a last partial block sum over compatible completions, canceling the coin factors on the unobserved bits. Thus the encoding is affine on these laws.

For \hyperref[thm:2]{Theorem~2} omit markers. Every finite binary word has positive probability. Use a register \((k,c,j)\) containing the next bit position \(k\), the whole code \(c\) and the state index \(j\) after its letter. Write \(D_c=T_{f(c)}/d_{f(c)}\). The initial weight at \((0,c,j)\) is \((D_c a)_j\), with zero weight elsewhere. Emit the indicated bit, advancing the position with weight one inside a block. On the last bit move to \((0,c',i)\) with weight \((D_{c'})_{ij}\). Use terminal weight \(\ell_j\) at every position. Summing over pending codes gives the prescribed partial-block marginals since \(\ell\sum_c D_c=\ell\). Halve every transition and terminal weight to implement stopping. This is a fixed-dimensional rational multiplicity automaton, with total mass \(2^{-j-1}\) at length \(j\). In the halting case the same construction on the positive rational model, with terminal row initially all ones, gives a rational PA. In the other direction choose one encoding \(c_y\) for each letter. Group the matrices of any binary probabilistic realization along \(c_y\), multiply that product by \(2^{b_0}d_y\) and double the terminal row. Evaluation on complete blocks gives a nonnegative representation of \(p\). This proves hardness.

For the upper bound, apply the finite word comparison of \hyperref[sec:3]{Section~3}. For real probabilities, search over sizes. At each size use the finite polynomial feasibility test on the unit cube, representing probabilities by squares and imposing all normalization and word equations. For rational probabilities, enumerate rational tables. Local normalization and equality with the given probability law imply almost sure termination. Every reachable state can then reach a stop, so discarding unreachable states gives a trimmed PA.

\Needspace{6\baselineskip}\section{Residual automata and convex hulls}\label{sec:5}\markright{Residual automata and convex hulls}

For a finite-word law \(q\), write \(q(w\Sigma^*)=\sum_v q(wv)\). If this prefix probability is positive, its residual law is \(q_w(v)=q(wv)/q(w\Sigma^*)\). A probabilistic residual automaton (PRA) is a probabilistic automaton (PA) whose continuation law at each state equals some \(q_w\). The prefix need only identify the continuation law, even if several hidden states are possible. Denis and Esposito \cite[Section~4]{r4} distinguish existence of a PRA for a language from recognition of a supplied presentation. To see why the input convention matters, take an initial state that always stops and an unreachable state that emits \(x\) and moves to the initial state. The only residual is concentrated on the empty word. Deleting the unreachable state changes the answer to recognition from no to yes.

\namedthm{3}{Residual presentations}\label{thm:3}\begin{claimbody}The following two problems on trimmed rational PAs are RE-complete.

\begin{itemize}
\tightlist
\item
  \textbf{Existence.} Does the law admit any finite PRA, with real or rational probabilities? The reduction uses a fixed alphabet and strictly positive eight-state PAs of Hankel rank eight, with independent uniform hidden states and stopping probability \(1/2\). Conditional on any transition, the output can be required to be within any prescribed positive relative tolerance of uniform. On affirmative inputs no computable function of input length bounds the minimum PRA size. Existence remains RE-complete for full-support binary PAs of bounded size. The same hardness holds for rational multiplicity automata promised to define stochastic languages.
\item
  \textbf{Recognition.} Is each state law of the supplied PA a residual? This remains RE-complete on six-state PAs promised equivalent to a five-state PRA.
\end{itemize}\end{claimbody}

\par\addvspace{4pt}\noindent\textbf{Criterion.} By \cite[Proposition~19]{r4}, a PRA exists exactly when finitely many residuals generate all residuals by convex combinations. Indeed in a PRA the state laws themselves are residuals and every residual is a posterior mixture of state laws. Conversely, take a finite list of residuals whose hull contains \(q\) and the result of conditioning any listed law on any possible first letter. Represent \(q\) by an initial mixture. From each listed law stop with its empty-word probability and distribute each letter\textquotesingle s mass using the corresponding mixture of successor laws. Induction on word length proves the claim. Any unused states may be removed.

The criterion also identifies PRA existence with weak guessability over \(\mathbb R_{\ge0}\) in the sense of Daviaud and Johnson \cite[Theorem~3.6]{dj}. Divide each nonzero Hankel row by its total mass. Nonnegative generation by finitely many rows becomes convex generation by the corresponding residuals, and rescaling reverses the implication.

To enumerate certificates, list prefixes and check each for a positive continuation. Test the initial row and the one-letter extensions for nonnegative generation by the listed rows. These are rational linear systems. Only finitely many suffixes are needed by the word-span argument. Rational feasible coefficients suffice, and membership of every row follows by extending the identities one letter at a time. Recognition instead lists a witness prefix for each supplied state. Its normalization factor is the sum of the state weights reached after that prefix, since termination is almost sure. Compare the continuation rows after cross multiplication.

Even for a signed rational presentation of a stochastic language, prefix masses are rational. On the finite-dimensional span of the rows \(v\mapsto q(uv)\), put \(Df(v)=\sum_y f(yv)\). All rows are summable. If \(f=Df\), then \(|f(uw)|\le\sum_y|f(yuw)|\). Summing over \(u\) forces \(f(w)=0\) for every \(w\), since the right side omits \(u=\varnothing\) from the original sum. Thus \(I-D\) is invertible. Its matrix in a row basis is rational, as is seen on a nonsingular finite minor. Solve \((I-D)f=q(u\,\cdot)\) in that basis. Summing over all words gives \(q(u\Sigma^*)=f(\varnothing)\), which is rational. Hence the mixtures reconstructed from the row certificates have rational probabilities. Restriction to reachable states preserves every retained state law and never increases the size.

\Needspace{4.5\baselineskip}\subsection{An eight-state source}

Write \(x=(C,z)=(X,u_1,\ldots,u_6)\), where \(C\) is symmetric of order three, \(X=C_{11}\), and the \(u_j\) comprise the five remaining distinct entries and \(z\). Append a mass coordinate \(\ell\), suppressed at unit mass. Put \[
\begin{aligned}
 P&=\{0\le X\le1,\quad u_j\ge-X/100,\quad\textstyle\sum_j u_j\le X/8\},\\
 a&=(1/2,0,\ldots,0),\qquad g_*=(v_\varnothing v_\varnothing^{\mathsf T},1).
\end{aligned}                                                         \tag{10}\label{eq:10}
\] The simplex \(P\) contains \(a\) strictly. Its vertices are the origin \(g_0\) and seven points \(g_1,\ldots,g_7\) at \(X=1\). For a large integer \(R\ge100\) let \(\lambda=R^{-2}\) and \[
 \mathcal B=\{x:x_j-a_j\ge-R\ (1\le j\le7),\quad \textstyle\sum_j(x_j-a_j)\le R\},
\] with \(x_1=X\). This simplex has centroid \(a\) and contains \(P\) and \(g_*\) strictly. Each letter below specifies a homogeneous linear map \(G\) by its mass \(m(x)\) and normalized output \(y(x)\). It sends \((1,x)\) to \((m(x),m(x)y(x))\). \[
 \begin{array}{c|c|l}
 \text{letter}&\text{mass}&\text{output}\\ \hline
 \text{start}&1&g_*\\
 \text{tile }i&1&F_i(x)=(\lambda M_i C M_i^{\mathsf T},\lambda z/2)\\
 \text{reset }0&1&0\\
 \text{reset }j,\ 1\le j\le7&1+\lambda x_j&g_j
 \end{array}                                                         \tag{11}\label{eq:11}
\] All masses are positive and all outputs interior to \(\mathcal B\), since \(\|x\|_\infty\le8R\) there and \hyperref[eq:2]{(2)} gives \(\|F_i\|_\infty\le2\lambda\). Each \(F_i\) preserves \(P\). It fixes zero. Elsewhere in \(P\), \(|u_j|\le0.175X\). Before scaling by \(\lambda\), \hyperref[eq:2]{(2)} changes \(X\) by at most \(X/100\), bounds the five other matrix entries in absolute value by \(X/1000\) and sends \(z\) into \([-X/200,0.0875X]\). These bounds imply \hyperref[eq:10]{(10)} after scaling.

Identify \(a\) with its unit-mass lift. For \(h\) maps in \hyperref[eq:11]{(11)} set \(L_0=10001\) and \(\delta=1/(L_0h)\), use \(\delta G\) for each, and split \[
                         a\ell-\delta\sum G                           \tag{12}\label{eq:12}
\] equally over \((L_0-1)h\) further letters. Each active mass is at most two, and the normalized outputs in \hyperref[eq:11]{(11)} have sup norm at most two. Thus \hyperref[eq:12]{(12)} has mass at least \(1-2/L_0\). Its normalized output differs from \(a\) by at most \(5/(L_0-2)<1/1000\) in each coordinate and therefore belongs to the interior of \(P\).

In barycentric coordinates of \(\mathcal B\), column \(i\) of a letter matrix is the barycentric vector of the image of vertex \(i\) multiplied by its mass. Thus all entries are strictly positive. Only the start and the remainder depend on \(n\), quadratically in \(b^{-n}\). The matrix sum has all entries \(1/8\) and the initial distribution is uniform. Stop independently with probability \(1/2\) at each step.

To bound the output bias, divide each letter mass before stopping by \(\delta\). At every vertex the resulting value differs from one by at most \(8/R\) by \hyperref[eq:11]{(11)} and averaging in \hyperref[eq:12]{(12)}. For output \(y\), the eight barycentric weights are \[
 \frac{1-\sum_j(y_j-a_j)/R}{8},\qquad
 \frac{1+(y_j-a_j)/R}{8}\quad(1\le j\le7).
\] Each differs from \(1/8\) by at most \(18/(8R)\). The conditional letter probability given a transition is the product of the mass and the corresponding weight divided by \(1/8\). Its relative error from uniform is at most \(8/R+18/R+144/R^2\le36/R\). The alphabet was fixed before choosing \(R\).

\par\addvspace{4pt}\noindent\textbf{Observability.} The continuation law depends affinely on the normalized point reached. It recovers \(x\) affinely since each single-letter word for reset \(j>0\) has probability \(\delta(1+\lambda x_j)/4\). All eight vertices of \(P\) are reached by resets. Their residuals are affinely independent. Since each has empty-word mass \(1/2\), they are linearly independent as well. They are positive multiples of Hankel rows, so the rank is exactly eight.

\par\addvspace{4pt}\noindent\textbf{Finite generation.} The convex hull \(K\) of reachable points is the convex hull of \(P\) and all tile descendants of \(g_*\), including the seed. Every other letter sends points into \(P\) or to the seed. Every vertex of \(P\) and every seed descendant is reachable. These points form a compact set, since long descendants converge uniformly to the reset point zero. Its convex hull \(K\) is compact in finite dimension. Every extreme point of \(K\) belongs to this generating set, as a nontrivial finite convex combination would violate extremality. In particular no vertex needs to be supplied by an unattained limit. After \(j\) tiles forming \(w\) the point has \[
             C=\lambda^j v_w v_w^{\mathsf T},\qquad
             X=\lambda^j d_w^2,\qquad z=\lambda^j2^{-j}.              \tag{13}\label{eq:13}
\] On halting, \hyperref[eq:3]{(3)} bounds \(d_w^2\) away from zero. Before scaling, all other coordinates tend uniformly to zero, so all sufficiently deep descendants enter \(P\). On nonhalting, \hyperref[eq:3]{(3)} gives unbounded ratios \(z/X\). A polytope in \(X\ge0\) with \(X=0\) implying \(z=0\) must have \(z\le cX\) by checking its vertices. On \(K\) the implication follows from \hyperref[eq:10]{(10)} and \hyperref[eq:13]{(13)}, since each point is a finite convex combination of generators with \(X\ge0\). Thus precisely the halting inputs have a polyhedral hull, proving the existence claim by the criterion.

\par\addvspace{4pt}\noindent\textbf{The minimum size.} In the finite case the minimum PRA size equals the vertex count, since all vertices are reachable and every generating list contains each vertex. For this constructed family, given \(n\) and a budget \(d\), we can decide whether at most \(d\) states suffice. First, search for a level of the tile tree lying entirely in \(P\). Once found, all deeper levels stay in \(P\) and rational linear programming gives the exact vertex count.

A second test detects insufficient budgets even when the first search fails to stop. Put \(r=\lambda/2\) and \(c_m=4b^{2(3m+1)}\). For every \(m\ge0\), \[
                 z\le c_m X+r^m/4\qquad\text{on }K.
\] Indeed \(|U_w|\le3m\) for words of length at most \(m\), so the first unequal digit gives \(|d_w|\ge b^{-(3m+1)}/2\). Deeper descendants have \(z\le r^{m+1}\le r^m/4\), and the inequality also holds on \(P\).

A matching word of length \(m\) has \(d_w^2\le4^{-m}\). By \hyperref[eq:13]{(13)} its point satisfies \[
                    z>2^m X/4+r^m/2.
\] Thus in any finite generating list for \(K\), some generator must satisfy the same strict inequality. Such a generator has \(z>r^m/2\) and hence \(c_m X>z/2\) by the preceding upper bound. It cannot work again at a length \(k>8c_m\), which would require \(z>2^kX/4\ge2c_mX\).

Starting at \(m_0=0\), take \(m_{i+1}=m_i+8c_{m_i}+1\). A matching word at depth \(m_d\) has matching prefixes at all \(d+1\) chosen depths, so it forces more than \(d\) generators. Test that level by finite enumeration. If no word matches there, \hyperref[eq:3]{(3)} and the tree characterization ensure the first search terminates. This proves decidability for each input and budget together. A computable bound in the affirmative cases would decide halting even if given as a function of table length. Compute the table from \(n\), measure its encoded length and apply the test to \(n\) and the resulting bound.

\par\addvspace{4pt}\noindent\textbf{Binary alphabet.} Use \hyperref[eq:decode]{(9a)} with \(L=b_0+1\) on the unstopped eight-state source. Choose \(b_0\) large enough for a surjection sending \emph{every} code ending in zero to reset zero, whose probability before stopping is always \(\delta\). Let \(d_0\) be the number of codes for reset zero and \(\rho=\delta/d_0\). Give the independent marker probability \(p_*=1-\rho/2\) of one. Use the register of \hyperref[sec:4]{Section~4} with the marker included in the block, weighting each code matrix by its marker probability. The binary PA has fixed size and full support. Every initial block and successor index has positive weight at phase zero by strict positivity, and following its bits reaches every later phase. Every register stops with probability \(1/2\).

At a block boundary the residual assigns mass \(p_*/2\) to the prefix one. At any data position the completion by all zeros has conditional probability at least \(\rho\) before stopping. Indeed its complete data code ends in zero and thus has probability \(\rho\) given earlier blocks. The independent marker cancels and conditioning on the observed data prefix divides by at most one. The stopped prefix-one probability is therefore at most \((1-\rho)/2<p_*/2\).

Boundary residuals therefore form an exposed face of the residual hull after taking convex combinations. By \hyperref[eq:decode]{(9a)} their hull is an affine, injective image of the original residual hull. Every original prefix can be encoded, and observing the precise boundary blocks reveals the decoded letters with no further information about the original source. If the encoded hull has finite residual generators, its exposed face is generated by those attaining the maximum. Pulling them back gives finite generation for the original language. Conversely, condition finite boundary generators on each partial block. Conditioning reweights convex combinations, so these finitely many residuals suffice.

\Needspace{4.5\baselineskip}\subsection{A geometric corollary}

Kirat and Kocyigit study polyhedral convex hulls in \cite{kk10}. For a single common linear part they state a finite bound in \cite[Theorem~3.1]{r5}. Version~3 of that note gives no proof of the bound. We use several distinct linear parts and prove the following independently.

\par\addvspace{5pt}\noindent\textbf{Corollary.}\enspace \emph{For invertible rational affine contractions of \(\mathbb R^7\), deciding whether the attractor has a polyhedral convex hull is RE-complete. This holds for a fixed list of linear parts of Euclidean operator norm at most \(1/4\), with just one translation varying. In the polyhedral cases there is no computable vertex bound in terms of input length.}

For this construction fix the tile multiplier at \(\lambda=1/100\) independently of the eight-state presentation. Use these \(F_i\) and the maps \(x\mapsto(x+3g)/4\) for \(g=g_*,g_0,\ldots,g_7\). Invertibility follows from \hyperref[eq:2]{(2)}, and \(\|F_i\|_2\le\sqrt7\|F_i\|_\infty\le 2\sqrt7\lambda<1/4\). Only the map with \(g=g_*\) depends on the input. The attractor lies in \(K\) by forward invariance and contraction, and contains each specified fixed point and its tile descendants. Thus its convex hull is \(K\). The vertex budget test above applies directly to this hull, since it uses only preservation of \(P\) and \(0<\lambda/2\le1/4\) for the depth estimates. A computable bound on the vertex count would decide halting by computing the affine data from \(n\) and testing that budget.

For the upper bound, let \(S\) be the attractor of the supplied contractions \(A_i\). Enumerate nonempty finite rational lists \(V\). Require each \(v\in V\) to equal some \(A_i(w)\) with \(w\in V\), and require each image \(A_i(v)\) to belong to \(\operatorname{conv}V\). These are finite rational tests. They certify equality of the two hulls. Indeed, any bounded set with predecessors in itself lies in every nonempty closed forward-invariant set. Follow \(n\) predecessors of a point and apply their maps in reverse order to any one point of the comparison set. The error tends to zero by uniform contraction. Apply this fact to \(S\) and \(\operatorname{conv}V\), then to \(V\) and \(S\).

Conversely, if \(\operatorname{conv}S\) is a polytope, the images of its vertices generate it by affinity and \(S=\bigcup_i A_i(S)\). Each vertex therefore has a vertex predecessor. Following predecessors repeats a vertex. This gives a cycle vertex as the unique fixed point of a rational affine contraction, hence rational by linear algebra. Propagating forward gives rational coordinates for every vertex, so the vertex list passes both tests.

\Needspace{4.5\baselineskip}\subsection{Recognizing the supplied presentation}

For this last reduction add cleanup tiles \(cHd\mapsto cH\) and \(cHd\mapsto\varnothing\) for every halted head \(H\) and unmarked symbols \(c,d\), including delimiters. Continue to use \hyperref[eq:2]{(2)}, with the empty string having fraction zero and scale one. Then \[
          (\exists w\colon d_w=0)\quad\Longleftrightarrow\quad
                        \text{the machine halts}.                     \tag{14}\label{eq:14}
\] View the unmatched bottom string as a queue. If the first letter is unmarked, a copy tile moves it to the back. On halting, rotate until a triple \(cHd\) is at the front. If more than three symbols remain, the shrinking tile removes \(d\) and appends \(cH\). The remaining queue still has length at least three and contains exactly one halted head, immediately preceded by \(c\). Rotate the unmarked symbols before this pair by copies. Another unmarked symbol now follows the head, so the next step can shrink again or erase the final triple at length three. Conversely, equal fractions imply equal strings by the nonzero digits. Before the first cleanup the bottom leads by at least three symbols. Every consumed triple must therefore match letters already written, forcing the simulation up to a halted head exactly as in \hyperref[eq:3]{(3)}.

For \(x=(v,z)\in\mathbb R^4\) use \[
 \Delta=\{x_i\ge-1,\ \textstyle\sum_i x_i\le1\},\quad
 a=(0,0,0,-1/4),\quad t=(0,0,0,1/4),\quad \gamma=1/100.
\] Use three types of unit-mass maps \[
 \begin{aligned}
  \text{start}&\colon x\mapsto(\gamma v_\varnothing,0),\\
  \text{tile }i&\colon x\mapsto(\gamma M_i v,\gamma z),\\
  \text{finish}&\colon x\mapsto(\gamma v_1,\gamma z,0,1/4).
 \end{aligned}
\] Since \(|x_j|\le4\) and the absolute row sums of \hyperref[eq:2]{(2)} are at most two even for the cleanup tiles, these maps send \(\Delta\) into its interior. Add resets to the five vertices of \(\Delta\) with masses \(1\) and \(1+\gamma x_j\) for \(1\le j\le4\). These distinguish the normalized points through one-letter probabilities. With \(h\) active letters scale all maps by \(1/(1000h)\) and add a single remainder as in \hyperref[eq:12]{(12)} based at \(a\). Each active mass is at most two and all images have sup norm at most four. Thus the normalized remainder is within \(2(4+1/4)/998<1/64\) of \(a\) in each coordinate. Its last coordinate is below \(-1/8\) and each barycentric weight exceeds \(1/10\).

Barycentric weights on the vertices, multiplied by image mass, give a five-state PRA after independent stopping with probability \(1/2\). Every vertex is reached by a reset. Add a sixth state at \(t\), using the same barycentric rule for its letter images. For the remainder letter and initial mixture assign conditional weight \(1/10\) to \(t\), subtracting one tenth of its barycentric coordinates from the corresponding vertex weights. The bounds above keep all five adjusted weights positive. Linearity preserves the continuation law attached to each chart point, and the initial mixture represents \(a\) in either construction.

The enlarged table is trimmed. Every initial weight is positive and each state stops with probability \(1/2\). The reset letters still reach the five original vertices, so only the sixth state needs a residual witness. By the separating one-letter probabilities it has one exactly if the normalized orbit hits \(t\). Only a finish can do so, since vertex last coordinates are \(-1\) or \(4\) and all other maps miss \(1/4\). A finish hits \(t\) precisely from \(v_1=z=0\). Zero \(z\) requires a start followed solely by tiles \(w\), when \(v_1=\gamma^{1+|w|}d_w\). Equation \hyperref[eq:14]{(14)} now proves the recognition claim. The sixth continuation law is a convex combination of the other five. For \(\mathbb R_{\ge0}\)-reduced presentations recognition is decidable and PSPACE-complete \cite[Propositions~20--21 and Corollary~1]{r4}.

\Needspace{11\baselineskip}
\phantomsection\pdfbookmark[1]{Lean verification}{leanmap}\label{sec:lean}
\markright{Lean verification and references}
\par\addvspace{11pt}\noindent{\color{ink}\large\bfseries Lean verification}\par\nobreak
\begingroup\small\parindent=0pt
Lean treats real classical probabilities and complex quantum instruments. The proof archive includes the Choi encoding, tangent obstruction, finite grid decision, computable margin and finite-sample bound. The trimming results track the accessible states and preserve the size budgets. For the exact quantifiers and definitions see \texttt{logs/Statements.txt} and \texttt{logs/Definitions.txt}.

\par\medskip
\textbf{Reproduction.} Check \texttt{sha256sum -c SHA256SUMS} and run \texttt{lake update}, \texttt{lake exe cache get} and \texttt{lake build}. Then run \texttt{lake env lean} on each of \texttt{Audit.lean}, \texttt{Statements.lean} and \texttt{Definitions.lean}. The release build used Lean 4.24.0 directly with pinned dependencies. It compiled every paper module from source in an isolated directory. Lean checks the formal statements. Their correspondence with this text requires mathematical review.

\par\endgroup\par\medskip
\begingroup\footnotesize
\renewcommand{\arraystretch}{1.05}
\noindent\begin{tabular}{@{}p{.315\linewidth}@{\hspace{.025\linewidth}}p{.66\linewidth}@{}}
\textbf{Result}&\textbf{Lean declarations}\\[2pt]\hline
\raggedright Theorem 1. Fixed lists and simultaneous lower bound & \raggedright \texttt{MemorySize.publication}\hspace{.8em}\allowbreak \texttt{MemorySize.both\_unbounded}\tabularnewline[2.3pt]
\raggedright Encoding and realizations & \raggedright \texttt{TileMemory.Machine.diverges\_iff\_path}\hspace{.8em}\allowbreak \texttt{TileMemory.Compiler.universal}\hspace{.8em}\allowbreak \texttt{FirstInstrument.Spatial.spatial}\hspace{.8em}\allowbreak \texttt{FirstInstrument.coded\_choi}\hspace{.8em}\allowbreak \texttt{StrictMemory.StrictModel.paired\_chain}\tabularnewline[2.3pt]
\raggedright Rank obstructions & \raggedright \texttt{ClassicalMemory.unbounded\_rank}\hspace{.8em}\allowbreak \texttt{QuantumMemory.quantum\_rank\_diverges}\hspace{.8em}\allowbreak \texttt{QuantumMemory.no\_gram\_slack}\tabularnewline[2.3pt]
\raggedright Size tests and word cutoff & \raggedright \texttt{Budget.table\_decisions}\hspace{.8em}\allowbreak \texttt{Budget.raw\_complete}\hspace{.8em}\allowbreak \texttt{WordCutoff.compare}\hspace{.8em}\allowbreak \texttt{Budget.computable\_system}\tabularnewline[2.3pt]
\raggedright Uniform exponential testing & \raggedright \texttt{MemoryTest.certified\_on\_negative}\hspace{.8em}\allowbreak \texttt{MemoryTest.gap\_decisions}\tabularnewline[2.3pt]
\raggedright Theorem 2. Binary alphabet & \raggedright \texttt{BinaryPA.Search.binary\_theorem}\hspace{.8em}\allowbreak \texttt{BinaryPA.Trim.probabilistic\_iff}\tabularnewline[2.3pt]
\raggedright Theorem 3. Existence and size & \raggedright \texttt{BinaryPA.pra\_criterion}\hspace{.8em}\allowbreak \texttt{BinaryPA.all\_binary\_existence}\hspace{.8em}\allowbreak \texttt{Residual.Eight.Equal.eight\_states}\hspace{.8em}\allowbreak \texttt{Residual.Eight.Equal.trimmed\_binary}\hspace{.8em}\allowbreak \texttt{Residual.Eight.Equal.minimum\_decidable}\tabularnewline[2.3pt]
\raggedright Recognition on six states & \raggedright \texttt{BinaryPA.Recognize.Single.trimmed\_six}\tabularnewline[2.3pt]
\raggedright Corollary. Contractions and vertex counts & \raggedright \texttt{Residual.hull\_attractor}\hspace{.8em}\allowbreak \texttt{HullSearch.restricted\_complete}\hspace{.8em}\allowbreak \texttt{HullSearch.no\_vertex\_bound}\tabularnewline[2.3pt]
\hline
\end{tabular}
\endgroup

\clearpage
\begingroup\small
\pdfbookmark[1]{References}{refs}\makeatletter\let\@mkboth\@gobbletwo\makeatother

\endgroup

\begin{thebibliography}{12}
\setlength{\itemsep}{1.2pt}
\bibitem{r1} M. Vidyasagar. \href{https://doi.org/10.1007/s00498-011-0066-7}{The complete realization problem for hidden Markov models: a survey and some new results}. \emph{Math. Control Signals Systems} \textbf{23} (2011), 1--65.
\bibitem{r2} A. Monràs and A. Winter. \href{https://doi.org/10.1063/1.4936935}{Quantum learning of classical stochastic processes: The completely positive realization problem}. \emph{J. Math. Phys.} \textbf{57} (2016), 015219.
\bibitem{r3} M. Fanizza, J. Lumbreras and A. Winter. \href{https://doi.org/10.1007/s00220-023-04913-4}{Quantum theory in finite dimension cannot explain every general process with finite memory}. \emph{Commun. Math. Phys.} \textbf{405} (2024), 50. Numbering follows \href{https://arxiv.org/abs/2209.11225}{arXiv:2209.11225}.
\bibitem{kge} M. Kliesch, D. Gross and J. Eisert. \href{https://doi.org/10.1103/PhysRevLett.113.160503}{Matrix-product operators and states: NP-hardness and undecidability}. \emph{Phys. Rev. Lett.} \textbf{113} (2014), 160503.
\bibitem{fij} N. Fijalkow, E. Lefaucheux, P. Ohlmann, J. Ouaknine, A. Pouly and J. Worrell. \href{https://doi.org/10.1145/3704632}{On the Monniaux problem in abstract interpretation}. \emph{J. ACM} \textbf{72} (2025), article 11.
\bibitem{boyle} M. Boyle and K. Petersen. \href{https://doi.org/10.1017/CBO9780511819407.002}{Hidden Markov processes in the context of symbolic dynamics}. In \emph{Entropy of Hidden Markov Processes and Connections to Dynamical Systems}, Cambridge University Press (2011), 5--71. Numbering follows the \href{https://math.umd.edu/~mboyle/papers/BoylePetersen06Jan2010.pdf}{authors' manuscript}.
\bibitem{fawzi} H. Fawzi, J. Gouveia, P. A. Parrilo, R. Z. Robinson and R. R. Thomas. \href{https://doi.org/10.1007/s10107-015-0922-1}{Positive semidefinite rank}. \emph{Math. Program.} \textbf{153} (2015), 133--177. Numbering follows \href{https://arxiv.org/abs/1407.4095}{arXiv:1407.4095}.
\bibitem{ks} S. Kiefer and A. P. Sistla. \href{https://doi.org/10.1145/2933575.2933608}{Distinguishing hidden Markov chains}. \emph{Proc. 31st ACM/IEEE Symposium on Logic in Computer Science} (2016), 66--75.
\bibitem{r4} F. Denis and Y. Esposito. \href{https://doi.org/10.3233/FUN-2008-861-203}{On rational stochastic languages}. \emph{Fund. Inform.} \textbf{86} (2008), 41--77. Numbering follows \href{https://arxiv.org/abs/cs/0602093v1}{arXiv:cs/0602093v1}.
\bibitem{dj} L. Daviaud and M. Johnson. \href{https://lmcs.episciences.org/16316}{Feasibility of learning weighted automata on a semiring}. \emph{Log. Methods Comput. Sci.} \textbf{21} (2025), no.~3, article 15.
\bibitem{kk10} I. Kirat and I. Kocyigit. \href{https://doi.org/10.1142/S0218348X1000510X}{Remarks on self-affine fractals with polytope convex hulls}. \emph{Fractals} \textbf{18} (2010), 483--498.
\bibitem{r5} I. Kirat and I. Kocyigit. \href{https://arxiv.org/abs/1504.07396v3}{On the convex hulls of self-affine fractals}. arXiv:1504.07396v3 (2019).
\end{thebibliography}
\end{document}